\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,textwidth=158mm,textheight=229mm,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs}
\usepackage{needspace}
\usepackage[bookmarksnumbered=true,hidelinks]{hyperref}
\usepackage{bookmark}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{https://doi.org/#1}}}
\newcommand{\AuthorName}{Xiangzhi Cao}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\cl}{\mathcal P}
\newcommand{\tc}{\mathcal T_S}
\newcommand{\HH}{\mathcal H}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\step}[1]{\par\smallskip\Needspace{3\baselineskip}\noindent\textit{#1.}\enspace\ignorespaces}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Plane curves and twisted cubics of maximal contact with a smooth cubic surface},pdfauthor={\AuthorName}}
\title[Maximal contact with a cubic surface]{Plane curves and twisted cubics of maximal contact with a smooth cubic surface}
\author{\AuthorName}
\address{Nanjing Xiaozhuang University, Nanjing, China}
\email{aaa7756kijlp@163.com}
\date{}
\subjclass[2020]{Primary 14H50.
Secondary 14C05, 14J26, 14N10}
\keywords{Cubic surface, maximal contact, twisted cubic, monodromy, Hilbert scheme}
\begin{document}
\begin{abstract}
Let $S$ be a smooth complex cubic surface. We study smooth curves $C$ for which $S|_C$ is supported at a single point.
The twisted cubics with this property form a normal integral fourfold, locally a complete intersection. It is smooth for general $S$ and its singular locus always has dimension at most one.
We characterize the surfaces attaining this bound by an explicit one-parameter family up to projective equivalence. Each member gives a contact fourfold with a singularity of type $D_\infty$.
The proof uses a polar quadric to show that the differential of the map recording the osculating plane and the associated cube of a linear form vanishes at every singular point.
Over a dense open set this map is a connected finite \'etale cover of degree $648$. Its flat and quasi-finite loci coincide.
For smooth plane curves of degree $d\ge3$, the contact scheme is smooth with one component of dimension $\binom{d-1}{2}+3$ for each divisor of $d$.
For conics the span map has exactly $54-3e(S)$ positive-dimensional fibers, where $e(S)$ counts the Eckardt points of $S$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:introduction}
Fix a smooth cubic surface $S=V(F)\subset\PP^3$ over $\CC$.
A smooth integral curve $C$ of degree $d$, not contained in $S$, has
\emph{maximal contact} with $S$ at $p$ if
\[
                              S|_C=3d\,p.
\]
Ciliberto asked how large the family of such curves is, whether it is irreducible, and whether it is smooth~\cite[Problem~8]{Open}.
The point $p$ is free to vary.

Already in degree three the two kinds of smooth cubic curves give different answers.
The plane cubics of maximal contact form two disjoint smooth fourfolds.
The twisted cubics form a single normal fourfold. It is smooth for general $S$, and its singular locus always has dimension at most one.
We determine exactly when the upper bound is attained.

The table summarizes our results for embedded curves.
Here $\tau(d)$ denotes the number of positive divisors of $d$.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lcccc@{}}
\toprule
Curves & Dimension & Components & Smooth for & Reference \\
\midrule
Smooth conics & $3$ & $1$ & every $S$ & Prop.~\ref{prop:low} \\
Smooth plane curves, $d\ge3$ & $\binom{d-1}{2}+3$ & $\tau(d)$ & every $S$ & Thm.~\ref{thm:planecontact} \\
Twisted cubics & $4$ & $1$ & general $S$ & Thm.~\ref{thm:twisted}, \S\ref{sec:singular} \\
\bottomrule
\end{tabular}
\end{center}

For lines, Ikeda's marked triple-contact scheme is a smooth connected surface~\cite[Theorems~3.2(iv) and~3.5 in the arXiv version]{IkedaTangent}.
Deleting the flags on the $27$ lines contained in $S$ leaves the smooth irreducible surface of lines in our problem.

\Needspace{8\baselineskip}
\subsection*{Why a second cubic surface appears}
Suppose $C$ is a twisted cubic with $S|_C=9p$.
Since $C$ is embedded by the complete linear system $|\OO_{\PP^1}(3)|$, there is a unique plane $H=V(L)$ cutting out $3p$.
This is the osculating plane at $p$.
The sections $F|_C$ and $L^3|_C$ of the same line bundle have divisor $9p$, so their ratio is a nonzero constant.
There is a unique nonzero cubic form $\eta\in\langle L^3\rangle$ such that
\begin{equation}\label{eq:key}
                C\subset S_\eta:=V(F-\eta),\qquad H|_C=3p .
\end{equation}
Replacing $L$ by a scalar multiple leaves $\eta$ unchanged.
Conversely, the two conditions in~\eqref{eq:key} give $S|_C=9p$ whenever $\eta\ne0$.
They define a morphism $\rho_F$ from the contact fourfold $\tc$ to the space of nonzero cubes of linear forms, with the scalar retained.
For fixed $H$ the surfaces $S_\eta$ belong to a pencil studied by Dubouloz and Kishimoto~\cite[Section~3.1]{DK}.

How many curves give the same pair $([L],\eta)$?
For a general pair the answer is
\[
                          72\cdot9=648 .
\]
The two factors come from different choices.
A smooth cubic surface $S_\eta$ carries $72$ nets of twisted cubics~\cite[Theorem~1.1]{BK}.
Choose one and contract the six lines associated with it.
The twisted cubics of the net become lines in the plane, and $S_\eta\cap H$ becomes a smooth plane cubic.
The second condition in~\eqref{eq:key} picks out its nine flex tangents.

Counting the choices leaves open whether they all belong to one family.
For the $72$ nets we use the hyperplane sections of the cyclic cubic threefold $w^3=F$ and a theorem of Harris, Roth and Starr~\cite[Theorems~4.4 and~4.5]{HRS}.
For the nine flexes we let $\eta$ go to zero, remembering the plane $H$.
The surface is now $S$ itself. We can keep a single net fixed and vary the plane section.
This is the same monodromy problem that arises for plane curves.

\subsection*{Nine points on a plane section}
Write $E=S\cap H$ and suppose $E$ is smooth.
For the net just chosen, let $D$ denote the pullback of a line under the contraction.
The nine flexes in this plane model are the solutions of $3p\sim D|_E$.
For a plane curve of degree $d$ in $H$, the same question arises with $D$ replaced by the hyperplane class $h$ and with the equality imposed after multiplication by $d$.
Indeed, the intersection divisor on $E$ must be $3d\,p$, so
\[
          \big(\OO_E(3p)\otimes\OO_E(-1)\big)^{\otimes d}\simeq\OO_E .
\]
For $d=3$ the class in parentheses is either trivial or of order three.
These two possibilities account for the two families of plane cubics once we know that each order gives just one component and that no new component appears over a singular section.

For the universal family of smooth plane cubics, the torsion types and the connectedness of the corresponding covers are known~\cite[Lemma~4.13 and Section~6]{BPS},~\cite[Lemma~6.2]{BC}.
A connected cover can split on restriction to a smaller family.
Here every plane section belongs to one fixed surface.
Lemma~\ref{lem:roots} determines the affine monodromy in this family, starting from Lvovski's theorem on its linear part~\cite[Proposition~6.1]{Lv}.
We use the lemma both to count the plane components and to connect the nine choices in a net.
Sections~\ref{sec:plane}--\ref{sec:twisted} treat the singular sections and the special parameters of~$\rho_F$.

\subsection*{Two kinds of singular behavior}
When three lines of $S$ meet at a point, called an \emph{Eckardt point}, their plane cuts out those three lines.
In a contraction that maps them to three lines, a general line through their common image meets all three branches at once.
These lines account for pencils in the fibers of $\rho_F$. The map fails to be flat precisely at the curves with an Eckardt osculating plane (Corollary~\ref{cor:eckardt}).
Over such a plane with $S_\eta$ smooth, the fiber consists of $24$ generically double pencils, each with three members removed and two embedded points (Proposition~\ref{prop:fiber}).
For conics the span map has exactly $54-3e(S)$ positive-dimensional fibers, each generically of multiplicity five, where $e(S)$ is the number of Eckardt points (Proposition~\ref{prop:conicfibers}).

The singularities of the fourfold itself satisfy a stronger constraint.
At a singular point $[C]$, the polar criterion of Proposition~\ref{prop:polar} shows that the Zariski tangent space to $\tc$ equals the tangent space to the fiber of $\rho_F$ through $[C]$.
Consequently each irreducible component of the singular locus is contracted.
Theorem~\ref{thm:normality} gives the dimension bound and normality.

By Theorem~\ref{thm:classification}, the singular locus is one-dimensional precisely when $S$ is projectively equivalent to
\[
          \kappa d^3+a^2d-b^3-4ad^2+6bcd-2c^3=0,
          \qquad \kappa\in\CC\setminus\{0,4\}.
\]
For each member, Theorem~\ref{thm:jump} gives an explicit point with analytic equation
$y_1^2+y_2^2+y_3^2+U^2V=0$. The characterization makes no claim of uniqueness for $\kappa$.

\subsection*{The contact scheme}\label{sec:definition}
The equality $S|_C=mp$, where $m=3d$, must also record infinitesimal motions of $p$.
Let $B$ be one of the Hilbert loci in question with curves contained in $S$ removed, and let $\mathcal C\to B$ be its universal curve.
The restriction of $F$ cuts out an effective Cartier divisor on each fiber.
By the fiberwise Cartier criterion its zero scheme on $\mathcal C$ is a relative effective Cartier divisor, flat over $B$.
It is finite over $B$, being proper with finite fibers, and has degree $m$.
It gives a section $\sigma_F$ of the relative symmetric product.
We define the \emph{contact scheme} as the fiber product of the two maps
\[
       B\xrightarrow{\ \sigma_F\ }\Sym^m_B(\mathcal C)
        \xleftarrow{\ \Delta_m\ }\mathcal C,\qquad
       \Delta_m(p)=mp .
\]
We use the diagonal on the smooth curve $C$ even when a plane section of $S$ through $p$ is singular.

The diagonal $\Delta_m$ is a closed immersion.
Indeed it is proper and universally injective.
In a relative local parameter $t$, the first elementary symmetric function restricts to $mt$ on the diagonal.
As $m$ is invertible, this also shows that the map is unramified.
In particular the fiber product is a closed subscheme of $B$ and the marking is recovered uniquely over nonreduced bases.
For the corresponding diagonal construction on a fixed smooth boundary see~\cite[proof of Lemma~3.7]{MI}.

There is an equivalent description by equations.
On the family of marked curves require $F|_C$ to vanish on $mp$.
The resulting inclusion $mp\subseteq S|_C$ is an equality, since it gives a surjection between locally free algebras of the same rank.
The restriction of $\OO_C(3)$ to $mp$ pushes forward to a vector bundle of rank $m$.
Thus marking adds one parameter and vanishing imposes $m$ equations.
The expected dimension is $\dim B+1-m$. We verify it in each case.

We shall often read an intersection divisor first on one curve and then on the other.
The following observation permits this even in infinitesimal families.

\begin{lemma}\label{lem:exchange}
Let two smooth relative curves in a smooth family of surfaces meet in a finite flat subscheme $Z$ of degree $n$ over the base.
Let $p$ be a common section.
If $Z=np$ on one curve, then $Z=np$ on the other.
\end{lemma}
\begin{proof}
Let $\mathcal I$ be the ideal of the section in the ambient surface.
Its image in the structure sheaf of either curve is the ideal of the section there.
If $Z=np$ on the first curve, then $\mathcal I^n\OO_Z=0$.
On the second curve this means precisely that $Z\subseteq np$.
Equality follows from the equal-rank argument above.
\end{proof}

\section{Monodromy of division points on plane sections}\label{sec:monodromy}
Write $h=-K_S=\OO_S(1)$, and let $U\subset(\PP^3)^\vee$ be the open set of planes with smooth section $E=S\cap H$.
Denote the family of these sections by $\pi:\mathcal E\to U$ and its relative Jacobian by $J\to U$. A class $D\in\Pic(S)$ of anticanonical degree $D\cdot h=3$ defines a map
\[
 \delta_D:\mathcal E\longrightarrow J,\qquad
 (E,p)\longmapsto\OO_E(3p-D).
\]
For $r\ge1$ put $\mathcal R_r(D)=\delta_D^{-1}(J[r])$.
Locally in the \'etale topology, a choice of origin identifies $\delta_D$ with multiplication by three followed by a translation.
Thus $\mathcal R_r(D)\to U$ is finite \'etale of degree $9r^2$.
For $D=h$ its monodromy describes the contact points of plane curves.
For the pullback of a line under a contraction $S\to\PP^2$, it describes the flexes used in Section~\ref{sec:twisted}.

\begin{lemma}\label{lem:roots}
Suppose $D\notin3\Pic(S)$.
Choose a reference fiber $E$, a point $o\in E$ with $3o\sim D|_E$, and a symplectic basis of $J_E[3r]$. On identifying $\mathcal R_r(D)_E$ with $J_E[3r]$ by $p\mapsto\OO_E(p-o)$, the monodromy group is
\[
                 J_E[3]\rtimes\SL_2(\Z/(3r)\Z).
\]
Its orbits, and hence the irreducible components of $\mathcal R_r(D)$, are indexed by the exact orders $e\mid r$ of $\delta_D(E,p)$. The component of order $e$ has degree
$9e^2\prod_{\ell\mid e,\ \ell\ {\rm prime}}(1-\ell^{-2})$ over $U$.
In particular, $\mathcal R_1(D)$ is irreducible.
\end{lemma}
\begin{proof}
In the chosen coordinates, $\delta_D$ sends $x$ to $3x$.
Continuation along a loop acts linearly on differences and permutes the nine possible origins. It therefore acts by $x\mapsto Ax+b$ with $b\in J_E[3]$.
The linear action on $J_E[3r]$ is the reduction of the integral monodromy on first cohomology, by the Kummer sequence and a choice of primitive $(3r)$th root of unity.
Since $S$ is anticanonically embedded, Lvovski's theorem gives integral monodromy $\SL_2(\Z)$~\cite[Proposition~6.1]{Lv}.
The reduction map is surjective, so the monodromy group $G$ projects onto $\SL_2(\Z/(3r)\Z)$.

The kernel of this projection is a subgroup of translations $T\subseteq J_E[3]$.
Conjugation makes $T$ stable under $\SL_2(\mathbb F_3)$, which acts transitively on the nonzero vectors of $J_E[3]$.
Hence $T$ is either zero or all of $J_E[3]$. If $T=0$, the unique lift of the central matrix $-I$ is central in $G$. On the nine origins it acts as $x\mapsto b-x$. As multiplication by two is invertible on $J_E[3]$, this permutation has a unique fixed point, which centrality then forces every element of $G$ to fix.
The cover $\mathcal R_1(D)\to U$ would have a component of degree one, giving a section.

To rule out such a section, restrict to a general pencil of planes. A reducible or nonreduced plane cubic contains a line.
The planes through any of the $27$ lines on $S$ form a line in $(\PP^3)^\vee$, and a general pencil misses all $27$ of these loci.
Its base line meets $S$ transversely in three distinct points.
Each member of the pencil is therefore smooth at the base points.
Blowing them up gives a surface $b:Y\to S$ fibered over $\PP^1$, with integral fibers of class $G_0=b^*h-E_1-E_2-E_3$, where the $E_i$ are the exceptional curves.

The proposed section supplies a rational point of the generic fiber.
Write $P$ for its closure in $Y$.
The divisor $b^*D-3P$ is principal on the generic fiber by the defining relation for $\mathcal R_1(D)$.
Subtracting the divisor of the same rational function on $Y$ leaves a vertical divisor.
All fibers are integral and linearly equivalent, so $b^*D-3P\sim k G_0$ for some $k\in\Z$.
Write $[P]=b^*A+\sum a_iE_i$.
Comparison of the exceptional and pullback coefficients gives
\[
                 3a_i=k,\qquad D-3A=kh .
\]
It follows that $3\mid k$ and $D\in 3\Pic(S)$, a contradiction.

Thus $G$ contains all translations by $J_E[3]$.
Since its linear projection is surjective, $G$ is the asserted semidirect product.
Translations are transitive on the fibers of $x\mapsto3x$, and the induced linear action on $J_E[r]$ is transitive on the elements of each exact order $e\mid r$. Indeed, the elements of order $e>1$ correspond to primitive vectors modulo $e$.
Each extends to a determinant-one basis, and reduction from $\SL_2(\Z)$ to $\SL_2(\Z/e\Z)$ is surjective.
The zero element gives the orbit of order one. Counting primitive pairs modulo $e$ by the Chinese remainder theorem and taking the nine lifts of each pair proves the degree formula.
Finally, each connected component of the finite \'etale cover is smooth and irreducible.
\end{proof}

The classes used below have self-intersections $h^2=3$ and $(\pi_0^*[\mathrm{line}])^2=1$ for a contraction $\pi_0:S\to\PP^2$.
Neither square is divisible by nine, so Lemma~\ref{lem:roots} applies to both.

\section{Plane curves of degree at least three}\label{sec:plane}
For $d\ge2$ let $B_d$ parametrize pairs $(H,C)$ with $C\subset H$ a smooth plane curve of degree $d$ not contained in $S$. Put
\[
       m=3d,\qquad g=\binom{d-1}{2},\qquad N=\binom{d+2}{2}-1.
\]
Then $B_d$ is open in a $\PP^N$-bundle over $(\PP^3)^\vee$.
The span recovers $H$ in families. Indeed, the sequence
\[
 0\longrightarrow\OO_{\PP^3}\longrightarrow\mathcal I_C(1)
 \longrightarrow\OO_H(1-d)\longrightarrow0
\]
gives $h^0(\mathcal I_C(1))=1$ and $H^1(\mathcal I_C(1))=0$. By cohomology and base change, the linear forms vanishing on the curves form a line subbundle near $[C]$.
Its formation commutes with base change, so it cuts out the relative plane even over a nonreduced base.
Let $\cl_d\subset B_d$ be the contact scheme defined in Section~\ref{sec:definition}.

\begin{theorem}\label{thm:planecontact}
\bookmark[level=2,dest=theorem.\thetheorem]{Theorem \thetheorem.
Plane curves of higher degree}
For $d\ge3$, the scheme $\cl_d$ is smooth of pure dimension $g+3$ and has exactly $\tau(d)$ irreducible components.
Every component meets the locus where $E=S\cap H$ is smooth.
Two points of that locus lie on the same component if and only if their classes $\delta_h(E,p)$ have the same order.
\end{theorem}
\begin{proof}
\step{Lifting equations from a smooth section}
Over $U$, Lemma~\ref{lem:exchange} identifies the condition $E|_C=mp$ with $C|_E=mp$ in families.
The latter divisor has class $\OO_E(d)$ precisely when $d\,\delta_h(E,p)=0$.
Thus the possible markings are parametrized by $\mathcal R_d(h)$. It remains to see how many curves lie over one marking.

The restriction of degree-$d$ forms from $H$ to $E$ fits into the sequence
\[
 0\longrightarrow\OO_H(d-3)\xrightarrow{\ \cdot F|_H\ }
 \OO_H(d)\longrightarrow\OO_E(d)\longrightarrow0 .
\]
In particular, the restriction map $R$ on sections is surjective with kernel of dimension $g$, as in~\cite[Proposition~4.15]{BPS}. In families these kernels form a vector bundle $\mathcal K$.
Over $\mathcal R_d(h)$, let $p$ also denote the tautological section of $\pi$.
The line bundle $M=\OO_{\mathcal E}(d)(-mp)$ has zero class in the relative Picard scheme.
Rigidification along $p$ identifies $M$ with $\pi^*p^*M$.
Consequently $\mathcal L=\pi_*M$ is the line of sections of $\OO_E(d)$ vanishing along $mp$, compatibly with base change.

A plane equation up to scale that cuts out $mp$ on $E$ is a line in $R^{-1}\mathcal L$ projecting isomorphically to $\mathcal L$.
Such lines are precisely the images of splittings of
\[
 0\longrightarrow\mathcal K\longrightarrow R^{-1}\mathcal L
 \longrightarrow\mathcal L\longrightarrow0 .
\]
The splittings form an affine bundle under $\mathcal L^\vee\otimes\mathcal K$ of relative dimension $g$.
Smooth curves form a nonempty open subset in each fiber. Indeed, the projective linear system generated by a lift and the kernel has only $p$ as a base point.
Bertini gives smoothness away from $p$. At $p$, adding $F|_H$ times a form of degree $d-3$ varies the normal derivative freely, since the multiplying form can take any value there.
The smooth members therefore give a smooth scheme over $U$ of dimension $g+3$, with the components prescribed by Lemma~\ref{lem:roots}.

\step{Fibers over singular sections}
All plane sections of $S$ are reduced.
Along a repeated line all in-plane partial derivatives of $F$ would vanish.
The remaining derivative restricts to a binary quadratic on the line and has a zero there, contradicting the smoothness of $S$.

A reducible plane section cannot occur for $d\ge3$. If it consisted of three lines, each would meet $C$ with multiplicity $d$ at $p$, forcing three distinct tangent lines to the smooth curve $C$. If it consisted of a line and a smooth conic, their intersection multiplicities with $C$ at $p$ would be $d$ and $2d$.
Choose affine coordinates with the line $y=0$, and write $C$ near $p$ as $y=y(x)$ with $\operatorname{ord}_0 y=d$.
For an equation $q$ of the conic, the difference $q(x,y(x))-q(x,0)$ has order at least $d$.
The polynomial $q(x,0)$ is nonzero of degree at most two, so its leading term survives on $C$.
This contradicts contact of order $2d$.

Now let $E$ be an integral singular section.
Its smooth locus, after a choice of origin, identifies with its generalized Jacobian, $\mathbb G_m$ for a node and $\mathbb G_a$ for a cusp.
Multiplication by $m$ has exactly $m$ preimages of each point in the first case and one in the second. These are the numbers of smooth marks satisfying $\OO_E(mp)\simeq\OO_E(d)$.
Each such divisor determines one restriction up to scale.
At a cusp the parametrization $(t^2,t^3)$ gives intersection multiplicity two or three with any smooth branch through the cusp.
At a node at least one branch is transverse to $C$. If $a,b$ lie over the node on the normalization, the pullback of the plane equation has divisor $a+(m-1)b$ or $(m-1)a+b$.
Each divisor gives a unique section up to scale on the normalization, and both sections descend because their values at the two preimages are zero.

For $d\ge3$ each of these restrictions has a nonempty open set of smooth lifts in $\mathbb A^g$.
The same Bertini argument applies away from the mark, and at a smooth mark one can again vary the normal derivative.
At the node the simple zero on one branch already ensures smoothness of every lift at the mark.
Thus only finitely many restrictions occur for each singular $E$.
Since the singular sections form a proper closed subset of the three-dimensional space of planes, their inverse image in $\cl_d$ has dimension at most $g+2$.

\step{Smoothness of the contact scheme}
At a marked contact curve take local coordinates $(t,y,z)$ with $H=(z=0)$, $C=(y=z=0)$ and $p$ the origin. We may take $z$ affine linear and extend $t,y$ from $H$ by translation in the $z$-direction.
For a local equation $f$ of $S$, write $f(t,0,0)=a t^m+O(t^{m+1})$ with $a\ne0$.
The contact equations are the first $m$ coefficients of $f|_C$ in a parameter centered at the mark.
Their differential takes values in $\CC[t]/(t^m)$.

Moving $C$ in $H$ by $y=\epsilon u(t)$ and keeping the mark at $t=0$ gives the jet $f_y(t,0,0)u(t)$.
All sections of $N_{C/H}=\OO_C(d)$ occur as normal variations, since $H^1(H,\OO_H)=0$. Moreover, $u$ can be prescribed modulo $t^{m-1}$. Indeed, maximal contact gives $\OO_C(mp)=\OO_C(3)$, and adjunction gives
\[
 N_{C/H}(-(m-1)p)\simeq K_C(p),\qquad
 H^1(C,K_C(p))=H^0(C,\OO_C(-p))^\vee=0 .
\]

If $E$ is smooth at $p$, then $f_t(p)=0$ and $f_y(p)\ne0$. In-plane deformations span the jets modulo $t^{m-1}$.
Moving the mark to $t=\epsilon$ gives the remaining direction $ma t^{m-1}$. If $p$ is a node of $E$, factor $f|_H=AB$ locally, with $A$ defining the branch tangent to $C$.
The orders of $A,B$ along $C$ are $m-1,1$, and $A_y(p)\ne0$.
Thus $A_yB+AB_y$ has order exactly one, so in-plane deformations span $(t)$ modulo $t^m$.
Here $H=T_pS$ and $f_z(p)\ne0$.
Translating the plane, curve and mark together in the $z$-direction gives the jet $f_z(t,0,0)$ with nonzero constant term.

In both cases the differential is surjective.
The marked family is smooth of dimension $N+4$, so its contact locus is smooth of dimension $N+4-m=g+3$.
The boundary estimate shows that every irreducible component meets the open family over $U$.
The open family thus determines both the components and their labels.
\end{proof}

\begin{proposition}\label{prop:node}
At a marked contact over the node of an integral nodal section, the map sending a curve to its plane has analytic local form
\[
       (a,b,u_1,\ldots,u_g,s)\longmapsto(a,b,s^{3d}).
\]
This holds also for $d=2$, with $g=0$.
\end{proposition}
\begin{proof}
The quadratic part at the node is nondegenerate. Solve for the nearby critical point of the moving plane section and use the Morse lemma with parameters to write its equation as $ty=w$.
Choose $t$ to be a parameter on the branch of high contact.
The critical value, up to sign, is a coordinate $w$ on the space of planes. Indeed, normal translation of the plane has nonzero derivative there by smoothness of $S$, and motion of the critical point contributes zero. Complete $w$ to coordinates $(a,b,w)$.

Write the moving curve as $y=h(t)$, with mark $t=s$.
The coefficients of $(t-s)^1,\ldots,(t-s)^{m-1}$ in $th(t)-w$ have independent differentials in the curve variables by the preceding jet computation. For $d=2$ the same computation uses $\OO_{\PP^1}(4)$, which separates jets of length five.
Their common zero locus has coordinates $(a,b,w,u_1,\ldots,u_g,s)$, and there
\[
                 th(t)-w=b_0+(t-s)^m Q(t)
\]
with $Q(0)$ a unit depending on the parameters. Evaluating at $t=0$ gives the remaining equation $b_0=0$ in the form $w=-(-s)^m Q(0)$. Absorb the unit by taking a local analytic $m$th root and eliminate $w$.
\end{proof}

\section{The family of smooth conics}\label{sec:low}
On a fixed smooth plane cubic, the distinction between flexes and sextactic points accounts for the smooth contact conics~\cite[Section~4]{DIMP}.
For the sections of $S$, the latter points form a connected cover. A new case occurs on the boundary when the plane cuts out a conic and one of its tangent lines.

\begin{proposition}\label{prop:low}
\bookmark[level=2,dest=theorem.\thetheorem]{Proposition \thetheorem. Conics}
For every smooth cubic surface $S$, the contact scheme $\cl_2$ is a smooth irreducible threefold.
\end{proposition}
\begin{proof}
If $E$ is smooth, restriction identifies the space of plane quadrics with $H^0(E,\OO_E(2))$.
Thus $6p\sim2h|_E$ determines a unique conic. At a flex it is the doubled tangent line. Conversely, if this conic splits, both of its lines cut out $3p$ and hence coincide with the flex tangent.
The remaining $9\cdot 2^2-9=27$ points give smooth conics.
They are exactly the points for which $\delta_h(E,p)$ has order two~\cite[Proposition~6.8(2)]{BPS}.
The lifting construction of Section~\ref{sec:plane}, now with a unique lift, identifies $\cl_2|_U$ scheme-theoretically with this open and closed part of $\mathcal R_2(h)$. It is irreducible by Lemma~\ref{lem:roots}.

For integral singular $E$, the preceding analysis of smooth points, nodes and cusps applies with $m=6$.
The finitely many possible restrictions each determine at most one conic.
Three distinct lines are again excluded by uniqueness of the tangent. If $E=L+R$ is a line and a smooth conic, a contact conic $C$ must meet $L$ to order two and $R$ to order four at $p$.
Thus $T_pR=T_pC=L$. On $R$, the conics $2L$ and $C$ cut out the same divisor $4p$.
Their equations, after rescaling, differ by a multiple of the equation of $R$.
Hence $C$ lies in the pencil generated by $2L$ and $R$.
The integral singular sections vary in dimension at most two and have finite fibers.
The planes with reducible section vary in dimension at most one, since each contains a line of $S$, and their fibers have dimension at most one. It follows that $\dim(\cl_2\setminus\cl_2|_U)\le2$.

The jet calculation of Section~\ref{sec:plane} applies with $m=6$ at a smooth point or a node of the section.
Indeed $N_{C/H}\simeq\OO_{\PP^1}(4)$ supplies arbitrary jets of length five. In the remaining case $E=L+R$, let $A,B$ define $R,L$ locally in the coordinates of that calculation.
Their orders on $C$ are four and two.
Since $A_y(p)\ne0$, the normal derivative $A_yB+AB_y$ has order exactly two. In-plane deformations therefore span $(t^2)$ modulo $t^6$. To obtain the two remaining coefficients, move the plane, curve and mark together by the projective transformation whose affine expression is $z\mapsto z+\epsilon\ell$, with $\ell$ affine linear on $H$.
The resulting jet is $f_z\ell|_C$. As $H=T_pS$, the factor $f_z$ is a unit at $p$.
Taking $\ell=1$ and then a linear form vanishing simply on $C$ at $p$ spans the quotient by $(t^2)$.
The six contact equations thus have surjective differential on the smooth nine-dimensional marked family.
Their zero locus is smooth of dimension three, and the boundary estimate gives density of its irreducible open part.
\end{proof}

\begin{proposition}\label{prop:conicfibers}
Let $e(S)$ denote the number of Eckardt points of $S$.
The span map $\cl_2\to(\PP^3)^\vee$ has exactly $54-3e(S)$ positive-dimensional fibers.
Each has reduction $\mathbb G_m$ and completed local ring $\CC[[v,s]]/(s^5)$ at every closed point.
Over an integral nodal section the fiber has five points of lengths $1,1,1,6,6$. Over a cuspidal section the fiber is empty.
\end{proposition}
\begin{proof}
At a smooth mark on an integral singular section, the jet computation with the plane fixed gives a reduced point.
Of the six smooth marks on a nodal cubic, three are flexes, by multiplication by three on $\mathbb G_m$. The doubled tangent accounts for precisely these three.
The two divisors over the node obtained in Section~\ref{sec:plane} give smooth conics. A reducible conic would have both lines through the node and hence order at least two on each branch.
Proposition~\ref{prop:node} gives length six at each of the two points.
On a cuspidal cubic the unique smooth mark is a flex.

\step{Counting the exceptional planes}
For a line $L=(X=Y=0)$ on $S$ write $F=XQ_0+YQ_1$.
The two quadrics on $L$ have no common zero by smoothness, so the pencil gives a degree-two map $L\to\PP^1$. Its fibers are the intersections with the residual conics of the planes through $L$.
There are two simple ramification points by Riemann--Hurwitz.
At each one, either a smooth residual conic is tangent to $L$ or two further lines meet $L$ at the same point.
The latter possibility counts every Eckardt point three times. The former counts each tangent line and conic section once.
There are therefore $2\cdot27-3e(S)$ such planes.

\step{The fiber over a tangent line and conic}
Choose equations $y=0$ and $yz=x^2$ for the two components.
The pencil above gives precisely the smooth contact conics
\[
                       yz-x^2+\lambda y^2=0,\qquad \lambda\in\CC^*.
\]
Here $\lambda=0$ gives a curve contained in $S$, and the member at infinity is a double line.
These are all the positive-dimensional fibers by the preceding proof.

Fix $\lambda_0\ne0$. Normalize the coefficient of $yz$ to one and let $v$ be the coefficient of $y^2$ minus $\lambda_0$.
On $z=1$ write the varying conic as $y=x^2+q(x)$ with mark $x=s$.
Set the coefficients of $(x-s)^2,\ldots,(x-s)^5$ in $q(x)(x^2+q(x))$ equal to zero.
Their differentials in the conic directions are independent by the order-two jet calculation above. The kernel is the pencil direction, so $v,s$ are coordinates on this locus. There we have
\[
        q(x)(x^2+q(x))=A+Bx+(x-s)^6 U(x),
\]
where $U$ is a unit and the remaining ideal is $(A,B)$ in $\CC[[v,s]]$.

Write $q=\sum_{j\ge0}s^j q_j(x)$ over $\CC[[v]]$.
At $s=0$ the pencil gives the unique solution of the four equations for fixed $v$, so $q_0$ has order four in $x$.
For $1\le j\le3$ comparison of the coefficients of $s^j$ gives inductively
\[
      (x^2+2q_0)q_j=[s^j](A+Bx)+O(x^{6-j}).
\]
Indeed, each product $q_iq_{j-i}$ with $0<i<j$ has order at least $8-j$.
Divisibility by $x^2$ forces the linear polynomial on the right to vanish, giving $q_j=O(x^{4-j})$.
Thus $q^2\in(x,s)^8$. Comparing the constant and linear terms in $x$ now gives $A\in(s^6)$ and $B=6s^5U(0)+O(s^6)$.
Hence $(A,B)=(s^5)$.
\end{proof}

\section{The fourfold of twisted cubics}\label{sec:twisted}
Let $\HH=\operatorname{PGL}_4/\operatorname{PGL}_2$ be the $12$-dimensional Hilbert locus of smooth twisted cubics in $\PP^3$. On the open set where $C\not\subset S$, denote the contact scheme by $\tc$.
After an \'etale-local parametrization of $C$ by $\PP^1$, the restricted equation $F|_C$ gives a point of the projective space $\PP^9$ of binary nonics.
The condition $S|_C=9p$ is the scheme-theoretic inverse image of the ninth Veronese curve in this space.
The Veronese curve is smooth of codimension eight, so eight local equations suffice to define $\tc$. In particular, every irreducible component of $\tc$ has dimension at least four.

Put $V=H^0(\PP^3,\OO(1))$ and take $\PP(V)$ to parametrize lines in $V$.
Let $\overline A$ be the total space of $\OO_{\PP(V)}(-3)$ and let $A$ be the complement of its zero section. A point of $\overline A$ consists of a line $\langle L\rangle\subset V$ and a cubic form $\eta\in\langle L^3\rangle$. Write
\[
        H=V(L),\qquad S_\eta=V(F-\eta),\qquad E=S\cap H=S_\eta\cap H .
\]
The zero section allows the osculating plane to vary while the auxiliary surface stays equal to $S$.

\begin{theorem}\label{thm:twisted}
\bookmark[level=2,dest=theorem.\thetheorem]{Theorem \thetheorem.
Irreducibility and the degree of the cover}
For every smooth cubic surface $S$, the scheme $\tc$ is an integral local complete intersection of dimension four.
The incidence conditions~\eqref{eq:key} define a morphism $\rho_F:\tc\to A$ sending $C$ to $([L],\eta)$.
Over a dense open subset of $A$ this morphism is a connected finite \'etale cover of degree $648$.
\end{theorem}

\subsection*{The osculating plane in families}
Let $\pi:\mathcal Q\to\tc$ be the universal curve and $p$ its contact section. On every fiber, restriction identifies $V$ with the space of sections of $\OO_{\PP^1}(3)$.
Cohomology and base change therefore identify $V\otimes\OO_{\tc}$ with $\pi_*\OO_{\mathcal Q}(1)$.
The osculating plane is given by the line subbundle
\[
       \mathcal M=\pi_*\big(\OO_{\mathcal Q}(1)(-3p)\big)
                        \subset V\otimes\OO_{\tc}.
\]
Indeed, the bundle inside the pushforward is trivial on each rational fiber.
Its first cohomology vanishes, its pushforward commutes with base change, and evaluation identifies it with $\pi^*\mathcal M$.
The inclusion into $V\otimes\OO_{\tc}$ has rank one on every fiber. A local generator $L$ of $\mathcal M$ thus cuts out the relative divisor $3p$.

Taking third tensor powers and pushing forward gives the multiplication isomorphism
\[
       \mathcal M^{\otimes3}\ \xrightarrow{\ \sim\ }\
       \pi_*\big(\OO_{\mathcal Q}(3)(-9p)\big).
\]
The section on the right induced by $F$ is nowhere zero.
Its preimage $\eta$ is locally $aL^3$ with $a$ invertible. It defines a point of $A$ independently of the generator and hence gives $\rho_F$. Conversely, a family satisfying $C\subset S_\eta$ and $H|_C=3p$ has $S|_C=9p$ because $F|_C=\eta|_C$.
The construction recovers its given $([L],\eta)$. In particular, the scheme fiber of $\rho_F$ over a fixed parameter imposes $H|_C=3p$ on curves in $S_\eta$, with the contact section allowed to move over nonreduced bases as well.

\subsection*{The two finite covers}
Suppose first that $S_\eta$ and $E$ are smooth.
The $72$ nets $|D|$ of twisted cubics on $S_\eta$ correspond to the sets of six disjoint lines.
Each net gives the contraction $\pi_D:S_\eta\to\PP^2$ of those six lines, and its smooth members are the pullbacks of lines avoiding the six centers~\cite[Theorem~1.1]{BK},~\cite[Lemma~4.6]{HRS}. In a smooth family of cubic surfaces the relative scheme of lines is finite \'etale. Indeed, it is proper and the normal bundle of a line in its surface is $\OO_{\PP^1}(-1)$, with vanishing tangent and obstruction spaces.
Intersection numbers are locally constant.
Marking a set of six disjoint lines therefore gives a finite \'etale cover of degree $72$.
The corresponding divisor class has a line bundle representative \'etale locally.
For example, after ordering the six lines, add the first two to the strict transform of the line joining their centers.
The latter is the unique line on the surface meeting those two exceptional lines and disjoint from the other four.

The smooth anticanonical curve $E$ meets each exceptional line transversely in one point.
Its image under $\pi_D$ is a smooth plane cubic, and $\pi_D$ identifies $E$ with that image. A flex of the image is a point $p\in E$ satisfying
\begin{equation}\label{eq:flex}
                    \OO_E(3p)\simeq\OO_E(D).
\end{equation}
In families this is equality in the relative Picard scheme. As in Section~\ref{sec:monodromy}, the solutions form a torsor under the three-torsion of the relative Jacobian, finite \'etale of degree nine~\cite[Lemma~2.14]{BPS}. A flex tangent meets the image cubic only at its flex.
Its pullback is consequently a smooth twisted cubic exactly when the flex is distinct from every center.

Let $\overline A^\circ$ denote the locus where $S_\eta$ and $E$ are smooth and this last condition holds for every marked net and every flex. It is open because the locus where a marked flex lies on a contracted line is closed on the composite finite cover, and its image is closed in the smooth parameter locus.

To see that $\overline A^\circ$ meets the zero section, fix a contraction of $S$ and one of its centers $q$.
The curves $S\cap H$ run through the complete system of plane cubics through the six centers.
Among members smooth at $q$, having a flex there is closed, as can be seen by restricting the cubic to its tangent line.
Choose the conic through $q$ and four other centers, and a line through the sixth center missing $q$. No three centers are collinear, so the conic is smooth.
The resulting reducible member is smooth at $q$ and meets its tangent there with multiplicity two. A general smooth member therefore has no flex at $q$.
The same holds simultaneously for the finitely many centers of the $72$ contractions.

Write $A^\circ=\overline A^\circ\cap A$, a dense open subset of $A$.
Denote the two covers by
\[
            \overline B\xrightarrow{\ 9\ }\overline B_{72}
                         \xrightarrow{\ 72\ }\overline A^\circ ,
            \qquad B=\overline B|_{A^\circ}.
\]

\begin{lemma}\label{lem:inverse}
\bookmark[level=3,dest=theorem.\thetheorem]{Lemma \thetheorem.
Recovering a curve from the two choices}
There is a canonical isomorphism $B\simeq\rho_F^{-1}(A^\circ)$ over $A^\circ$.
More generally, over the whole locus where $S_\eta$ and $E$ are smooth, $\rho_F$ is the open part of the composite finite \'etale cover obtained by deleting the markings at which the flex is a center. In particular $\rho_F$ is \'etale throughout that locus.
\end{lemma}
\begin{proof}
Work over the smooth-pair locus, retaining precisely the markings for which the flex avoids the centers.
Choose a local representative of $D$ on the family of surfaces. On every fiber the restriction
\[
             H^0(S_\eta,\OO(D))\longrightarrow H^0(E,\OO_E(D))
\]
identifies the linear forms on the contraction plane with their restrictions to a smooth plane cubic. It is an isomorphism of three-dimensional spaces.
The higher cohomology vanishes on both sides, on the surface by~\cite[Lemma~4.6]{HRS} and on the elliptic curve by its positive degree.
The same restriction is thus an isomorphism of vector bundles after arbitrary base change.
This is also the arithmetic genus zero case of~\cite[Proposition~4.15]{BPS}.

Over the flex cover, equality~\eqref{eq:flex} in the relative Picard scheme makes $\OO_E(D-3p)$ a pullback from the base, as one sees by rigidifying along $p$.
The sections cutting out $3p$ consequently span a line subbundle of the bundle of sections on $E$.
Its unique lift gives a relative divisor $C$ in $|D|$.
The avoidance of the centers makes every fiber a smooth twisted cubic.
Since $C|_E=3p$, Lemma~\ref{lem:exchange} gives $H|_C=3p$.
Changing the representative of $D$ by a bundle from the base preserves the divisor, so this construction descends.

For the inverse, a family of smooth twisted cubics in $S_\eta$ is a relative Cartier divisor by the fiberwise Cartier criterion.
The six lines with intersection number zero against $C$ give the marking, since intersection numbers are locally constant on the relative line scheme. On each geometric fiber the resulting $D$ is the class of $C$. Moreover, $\OO(C-D)$ restricts trivially to each fiber.
Since $H^1(S_\eta,\OO)=0$, cohomology and base change identify it with the pullback of its rank-one pushforward.
Thus the classes agree over nonreduced bases. Lemma~\ref{lem:exchange} now gives $C|_E=3p$ from $H|_C=3p$, recovering the flex.
The unique lift above recovers $C$, proving the asserted isomorphism.
\end{proof}

\begin{lemma}\label{lem:connected}
\bookmark[level=3,dest=theorem.\thetheorem]{Lemma \thetheorem.
Connectedness of the cover}
The degree-$648$ cover $B\to A^\circ$ is connected.
\end{lemma}
\begin{proof}
Consider the smooth cubic threefold $Y=V(w^3-F)\subset\PP^4$.
The hyperplanes $w=L$ form an affine chart in the dual projective space.
Their sections of $Y$ identify with $S_{L^3}$ by projection to $\PP^3$.
For the smooth hyperplane sections of $Y$, the cover marking one of the $72$ nets is irreducible by Harris, Roth and Starr~\cite[Theorems~4.4 and~4.5]{HRS}. In fact, it is dominated by the open subset of the irreducible family of twisted cubics on $Y$ for which the span cuts out a smooth surface.

The map $V\setminus\{0\}\to A$, $L\mapsto([L],L^3)$, is surjective.
Over the inverse image of $A^\circ$, the pulled-back net cover is a nonempty open subset of the irreducible cover just described. It surjects onto $\overline B_{72}|_{A^\circ}$, which is therefore irreducible.
Every connected component of $\overline B_{72}$ maps onto $\overline A^\circ$ by finite \'etaleness, so every component meets that irreducible open.
Hence $\overline B_{72}$ is connected.

Now restrict to the nonempty open subset $U_0$ of the zero section contained in $\overline A^\circ$.
The surface is fixed there, so the first cover splits into $72$ copies of $U_0$.
Fix one copy, with class $D$.
Its preimage in $\overline B$ is the restriction of $\mathcal R_1(D)$ by~\eqref{eq:flex}.
Since $D^2=1$, the class $D$ is not divisible by three. Lemma~\ref{lem:roots} shows that this preimage is irreducible.
Every connected component of $\overline B$ surjects onto $\overline B_{72}$ and hence meets the same connected preimage.
This proves that $\overline B$ is connected. It is smooth, being \'etale over the smooth base $\overline A^\circ$, so it is irreducible.
Its nonempty open subset $B$ is irreducible as well.
\end{proof}

\subsection*{The remaining fibers}
Call the tangent plane at an Eckardt point of $S$ an \emph{Eckardt plane}.
The following estimate applies even when $S_\eta$ is singular.

\begin{lemma}\label{lem:boundary}
\bookmark[level=3,dest=theorem.\thetheorem]{Lemma \thetheorem.
Dimension of the remaining fibers}
Every fiber of $\rho_F$ has dimension at most one. Over a non-Eckardt plane it has at most $648$ geometric points, and at most $360$ if the plane section is singular.
\end{lemma}
\begin{proof}
Fix $([L],\eta)\in A$ and write $E=S_\eta\cap H=S\cap H$.
The first derivatives of $\eta$ vanish along $H$, so $S_\eta$ is smooth along $E$.
Its singular locus is finite, since every projective curve in $\PP^3$ meets $H$. A repeated factor of $F-\eta$ would give a surface of singularities, and two distinct factors would give a curve of singularities along their intersection.
Thus $S_\eta$ is integral. As a hypersurface with isolated singularities, it is normal by Serre's criterion.

A normal cubic surface is either a cone over a smooth plane cubic or has at worst rational double points~\cite[Sections~2.1 and~2.2]{LLSvS}. In the cone case, projection from the vertex maps every rational curve to a point of the elliptic base. Indeed, the induced map from the normalization extends across the preimage of the vertex and is constant by Riemann--Hurwitz.
Such a curve lies on a ruling, so the fiber is empty.

In the other case let $\sigma:W\to S_\eta$ be the minimal resolution, allowing the identity when $S_\eta$ is smooth.
Then $W$ is rational and $h_W=\sigma^*\OO_{S_\eta}(1)=-K_W$.
The lattice $h_W^\perp\subset\Pic(W)$ is negative definite of type $E_6$~\cite[Section~2.1]{LLSvS}. If $C$ belongs to the fiber, its reduced strict transform $\widetilde C$ maps isomorphically to $C$. Indeed, the restriction of $\sigma$ is a nonconstant proper birational map of integral curves, hence finite, and its target is smooth.
For $D=[\widetilde C]$, the projection formula and adjunction give
\[
         D\cdot h_W=3,\qquad D^2=1,\qquad
         D-h_W\in h_W^\perp,\qquad (D-h_W)^2=-2 .
\]
The $72$ roots of $E_6$ therefore give at most $72$ possible classes $D$.

\step{The contraction associated with $C$}
The divisor sequence for $\widetilde C$ and $H^1(W,\OO_W)=0$ give an exact sequence
\[
 0\longrightarrow\CC\longrightarrow H^0(W,\OO_W(D))
   \longrightarrow H^0(\widetilde C,\OO_{\widetilde C}(D))\longrightarrow0.
\]
The line bundle in the last term is $\OO_{\PP^1}(1)$.
Its sections generate along $\widetilde C$, and the defining section of $\widetilde C$ generates off that curve.
Thus $|D|$ is a base-point-free net. It gives a morphism $\pi:W\to\PP^2$ whose image has dimension two, since otherwise the pullbacks of two lines meeting off the image would have intersection zero.
The degree of $\pi$ is $D^2=1$, so $\pi$ is birational.

Let $\Sigma\subset\PP^2$ be the finite image of the exceptional locus of $\pi$.
The curve $\widetilde C$ is the full pullback of a line $\ell$. If $\ell$ passed through a point of $\Sigma$, its pullback would contain a contracted curve, whereas $\widetilde C$ is integral and has positive $D$-degree.
Thus $\ell$ misses $\Sigma$, and $\pi$ is an isomorphism over a neighborhood of $\ell$.

\step{Lines meeting the boundary cubic}
Since $E$ misses the singularities of $S_\eta$, its total transform $\widetilde E$ is isomorphic to $E$ and is reduced by Section~\ref{sec:plane}.
The pushforward $B_D=\pi_*\widetilde E$ is a reduced plane cubic.
Its degree is $D\cdot h_W=3$, and $\pi$ is an isomorphism off $\Sigma$, so distinct noncontracted components have distinct images of multiplicity one. On $\widetilde C$ we have $\widetilde E|_{\widetilde C}=(\sigma|_{\widetilde C})^*(H|_C)$, and on a neighborhood of $\ell$ the map $\pi$ identifies this intersection divisor with $B_D|_\ell$.
Thus $\ell$ meets $B_D$ at a single point.

If $B_D$ is integral, a smooth contact point $q$ determines the tangent line and satisfies $\OO_{B_D}(3q)\simeq\OO_{B_D}(1)$.
Multiplication by three gives nine possibilities on a smooth cubic, three on the smooth locus of a nodal cubic and one on that of a cuspidal cubic.
At a singular point the line must have a direction in the tangent cone, giving at most two additional choices.
If $B_D$ is a line and a smooth conic, a candidate must be tangent to the conic at a point common to both components.
For three distinct lines any candidate must pass through a point common to all three. Only in this case can the candidates form a pencil.

Thus, outside the pencil case there are at most nine choices for each $D$.
If $E$ is singular, its components have rational normalizations and $B_D$ cannot be a smooth cubic. The bound then drops to five.
This gives $72\cdot9=648$ and $72\cdot5=360$ respectively, counting geometric points without multiplicity.

In the pencil case the three components of $B_D$ are images of three distinct components of $\widetilde E\simeq E$.
Since $E$ is a reduced plane cubic, its three components are lines.
Each maps isomorphically onto its image line under $\pi$. If the original lines formed a triangle, two different vertices on the same line would map to the triple point of $B_D$, contradicting this isomorphism.
They therefore meet at a point $p$ of $S$.
Their plane contains two independent tangent directions to $S$ at $p$ and hence equals $T_pS$.

For clarity, the bounds on candidate lines give bounds on the dimension of the scheme fiber as well.
For each of the finitely many $D$, remove from the finite set or pencil of candidates the components of $B_D$ and the lines meeting $\Sigma$.
The universal line on the resulting reduced parameter space pulls back to a family of lines on $W$. On each line the bundle defining $\sigma:W\to S_\eta\subset\PP^3$ has degree three.
Its direct image has rank four and commutes with base change.
The locus where the four coordinate sections span this bundle is therefore open.
There the relative complete linear series embeds the family as twisted cubics and induces a morphism to the Hilbert scheme.
Every $C$ in the fiber occurs in one of these images, by the construction of $D$ and $\ell$.
Their dimensions are at most one and are zero unless $H$ is an Eckardt plane.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:twisted}]
Lemmas~\ref{lem:inverse} and~\ref{lem:connected} identify $\rho_F^{-1}(A^\circ)$ with a smooth irreducible fourfold.
The complement of $A^\circ$ in $A$ has dimension at most three.
There are only finitely many Eckardt planes, since each contains three of the $27$ lines of $S$.
The parameters with such a plane form a finite union of punctured lines in $A$. By Lemma~\ref{lem:boundary}, the preimage of that union has dimension at most $1+1=2$, while the preimage of the rest of $A\setminus A^\circ$ has dimension at most three.
Every component of $\tc$ has dimension at least four.
Thus $\rho_F^{-1}(A^\circ)$ is dense and $\tc$ is irreducible of dimension four.

The contact ideal in the smooth $12$-dimensional Hilbert locus consequently has height eight and is locally generated by eight elements.
Its generators form a regular sequence, so $\tc$ is a local complete intersection. It is Cohen--Macaulay and generically reduced, because its dense open over $A^\circ$ is smooth. A Cohen--Macaulay scheme has no embedded associated primes.
Generic reducedness therefore gives reducedness everywhere.
\end{proof}

\subsection*{The fibers over Eckardt planes}
Suppose that $H$ is an Eckardt plane, with $E=L_1+L_2+L_3$ and $p=L_1\cap L_2\cap L_3$.
When $S_\eta$ is smooth, write $h_\eta=-K_{S_\eta}$.
The nets on $S_\eta$ have classes $D=h_\eta+\alpha$ indexed by the $72$ roots of $E_6$~\cite[Theorem~2.1]{LLSvS}.
Since $h_\eta\cdot L_i=1$, the condition $D\cdot L_i=1$ for all $i$ selects the roots orthogonal to the three lines.
They form the root system of type $D_4$ associated with this tritangent plane~\cite[Section~4.3]{CvG}.

Here is a direct count.
Choose a plane marking with line class $\ell_0$ and exceptional classes $e_1,\ldots,e_6$.
After a change of marking we may write the three classes as $\ell_0-e_1-e_2$, $\ell_0-e_3-e_4$, $\ell_0-e_5-e_6$. Indeed, the usual list of the $27$ lines gives only one other pattern up to relabeling, namely $e_i$, $\ell_0-e_i-e_j$, $2\ell_0-\sum_{s\ne j}e_s$.
For $i,j,k,l$ distinct put $\gamma=\ell_0-e_i-e_k-e_l$.
The reflection $x\mapsto x+(x\cdot\gamma)\gamma$ sends $e_i$ to $\ell_0-e_k-e_l$ and fixes $\ell_0-e_i-e_j$.
Since it preserves $h_\eta$, the third class must correspond to the remaining pair. 
Write $\alpha=a\ell_0-\sum b_i e_i$.
Orthogonality and the root condition say
\[
  b_1+b_2=b_3+b_4=b_5+b_6=a,\qquad \sum b_i^2=a^2+2 .
\]
The left side of the second equation is at least $3a^2/2$, so $|a|\le2$.
For $a=0$ one pair is $(1,-1)$ in either order and the other entries vanish.
For $a=1$ each pair is $(1,0)$ in either order, and for $a=2$ every entry is one.
Negating the last two cases gives the negative values of $a$.
There are consequently $6+2\cdot8+2=24$ nets.

Related pencils occur in Hitchin's construction~\cite[Proposition~2]{Hitchin} and in the double-plane model of~\cite[Section~9.1.4]{Dolgachev},~\cite[Remark~3.4 and Section~4]{CR}.

\begin{corollary}\label{cor:eckardt}
\bookmark[level=3,dest=theorem.\thetheorem]{Corollary \thetheorem.
The criterion for quasi-finiteness}
The flat and quasi-finite loci of $\rho_F$ coincide. They consist precisely of the curves whose osculating plane is not an Eckardt plane.
In particular, $\rho_F$ is quasi-finite if and only if $S$ has no Eckardt points.
\end{corollary}
\begin{proof}
It suffices to check the two open loci at closed points.
Over a non-Eckardt plane the fibers are zero-dimensional wherever nonempty by Lemma~\ref{lem:boundary}. The source is Cohen--Macaulay and the target smooth, both of dimension four. Miracle flatness~\cite[Tag 00R4]{Stacks} therefore applies.

Now take any curve in a fiber over an Eckardt plane, allowing $S_\eta$ to be singular. Use $W,\pi,D,\ell,\Sigma$ from Lemma~\ref{lem:boundary}.
The three components of $\widetilde E$ are $(-1)$-curves meeting at $p$.
At most one is contracted by $\pi$, since the sum of any two has square zero and $D^\perp$ is negative definite.
At least two meet $\widetilde C$, so the unique point of intersection with $\widetilde E$ must be $p$.
Since $\ell$ misses $\Sigma$, none of the three curves through $p$ can be contracted.
Their positive $D$-degrees sum to three. Hence $B_D$ consists of three lines through $\pi(p)\notin\Sigma$.
The open part of the pencil through $\pi(p)$ constructed in Lemma~\ref{lem:boundary} contains $\ell$ and gives distinct curves through the given fiber point.
The local fiber dimension is one, excluding both quasi-finiteness and flatness, the latter by the flat dimension formula.

It remains to show that every Eckardt point actually contributes. Fix such a point $p$ and let $H=T_pS=V(L)$.
The member of the pencil $V(F-aL^3)$ at $a=0$ is the smooth surface $S$.
Openness of the smooth locus in the space of cubic equations therefore gives a nonzero $a$ for which $S_\eta$ is smooth, with $\eta=aL^3$.
Fix this parameter and a net $D$ with $D\cdot L_i=1$ for all $i$.
Its contraction $\pi_D$ maps the three lines isomorphically onto distinct lines $\ell_i$ through $q=\pi_D(p)$. If $q$ were a center, the strict transforms of the three lines would meet its exceptional divisor at distinct points corresponding to their three directions, although each contains $p$.
Hence $q$ is not a center.

A line through $q$ avoiding the six centers and distinct from the $\ell_i$ pulls back to a smooth twisted cubic $C$. It meets each $\ell_i$ transversely at $q$, so $E|_C=3p$.
These lines form a nonempty open subset of the pencil and give distinct curves over the same $([L],\eta)$.
This proves the converse.
\end{proof}

\begin{proposition}\label{prop:fiber}
\bookmark[level=3,dest=theorem.\thetheorem]{Proposition \thetheorem.
The scheme structure of the fiber}
Suppose that $H=V(L)$ is an Eckardt plane and $S_\eta$ is smooth.
The fiber $\rho_F^{-1}([L],\eta)$ is the disjoint union of $24$ schemes indexed by the roots of the $D_4$ subsystem above.
Each has reduction $\PP^1\setminus\{0,1,\infty\}$. In suitable coordinates $(m,b)$ on its net, the fiber has ideal
\begin{equation}\label{eq:fiber}
                 \big((m^2-m+1)b^2,\ b^3\big),\qquad m(m-1)\ne0 .
\end{equation}
Each piece has generic length two and two embedded points, at the roots of $m^2-m+1$ on $b=0$.
\end{proposition}
\begin{proof}
\step{The support in each net}
On the fixed smooth rational surface $S_\eta$, the Hilbert scheme of effective divisors in each twisted cubic class $D$ is the complete linear system $|D|$~\cite[Lemma~3.1]{MI}. In particular the open subschemes of smooth members of the different nets are disjoint, also for infinitesimal deformations.
This also follows from the divisor-class argument in Lemma~\ref{lem:inverse}.

Let $C$ be a geometric point of the fiber. At most one $L_i$ can be contracted by $\pi_D$, since the contracted lines are disjoint.
Each noncontracted line has positive intersection with $C$.
The common support of these intersections must be $p$, since at least two of the $L_i$ meet $C$. A smooth member of $|D|$ misses every contracted line. As $p\in C$ lies on all three $L_i$, none is contracted.
Their three positive intersection numbers against $D$ sum to $D\cdot h_\eta=3$, so each is one. Conversely, Corollary~\ref{cor:eckardt} constructs a pencil in each such net.

Retain the notation $\ell_i,q$ of that proof. If $\ell_i$ passes through $k_i$ centers, its strict transform has self-intersection $1-k_i=L_i^2=-1$.
Thus each $\ell_i$ passes through two centers.
Since $q$ is not a center, these three pairs partition the six centers.
Thus the lines through $q$ avoiding the centers are precisely the members other than $\ell_1,\ell_2,\ell_3$.
This describes the support in each net.

\step{The moving triple point}
The boundary $E$ is singular at $p$, so the prescribed-point construction for a smooth boundary point in~\cite[Definition~3.6 and Lemma~3.8]{MI} does not directly apply.
Instead we impose $H|_C=3p'$ on the smooth curve $C$ itself, retaining its moving contact section $p'$.
Choose affine coordinates at $q=(0,0)$ so the image of $E$ has equation $xy(y-x)=0$.
Write a nearby line as $y=mx+b$, on the open where $m(m-1)$ is invertible and the line misses the six centers.
This chart contains the whole support of the piece.
Intersection with the boundary is cut out on this line by
\[
       x(mx+b)((m-1)x+b)=A x^3+B b x^2+b^2x,\qquad
       A=m(m-1),\quad B=2m-1 .
\]
The leading coefficient is a unit, so the divisor lies in the affine coordinate $x$.
Over any base its equality with the triple of the section $x=t$ is equivalent to equality of the monic polynomial obtained by dividing by $A$ with $(x-t)^3$.
Comparing coefficients gives
\[
       -3At=Bb,\qquad 3At^2=b^2,\qquad At^3=0 .
\]
The first equation gives $t=-Bb/(3A)$.
Substitution in the other two gives $Qb^2=0$ and $B^3b^3=0$, where $Q=B^2-3A=m^2-m+1$.
Since $Q(1/2)=3/4$, the polynomials $Q$ and $B^3$ are coprime.
Multiplying a B\'ezout identity by $b^3$ gives the ideal~\eqref{eq:fiber}.
Along the support $b=0$ all three excluded directions have already been removed.
Removing the lines through centers elsewhere in the chart therefore has no effect on the scheme defined by this ideal.

\step{The embedded points}
Over $\CC(m)$ the fiber algebra has basis $1,b$.
Both roots of $Q$ are simple and neither is an excluded slope. In the coordinate ring of the chart the primary decomposition is
\[
        (Qb^2,b^3)=(b^2)\cap\bigcap_{Q(m_0)=0}(m-m_0,b^3).
\]
Indeed, $b^2 f$ belongs to the right side precisely when $f(m,0)$ vanishes at both roots, or equivalently when $f\in(Q,b)$. At each root the nonzero class of $b^2$ has annihilator $(m-m_0,b)$ in the local ring of the fiber.
These two maximal ideals are therefore the embedded associated primes.
Away from them the ideal is $(b^2)$.
\end{proof}

\clearpage
\section{Singularities of the contact fourfold}\label{sec:singular}
Is $\tc$ smooth for a general $S$? Varying $S$ turns this into a question about linear systems.
The marked twisted cubics $(C,p)$ form a smooth irreducible variety of dimension $12+1=13$.
For fixed $(C,p)$ the restriction map
\[
 H^0(\PP^3,\OO(3))\longrightarrow H^0(C,\OO_C(3))
                       \simeq H^0(\PP^1,\OO(9))
\]
is onto by projective normality.
The nonics vanishing along $9p$ span a line.
Its inverse image has dimension $20-10+1=11$.
These inverse images form a vector bundle by constant rank.
Projectivizing and discarding the forms that vanish identically on $C$, we obtain the incidence variety of triples $(C,p,[F])$ with $V(F)|_C=9p$.
It is smooth of dimension $13+10=23$.

Theorem~\ref{thm:twisted} shows that the projection to the space $\PP^{19}$ of cubic surfaces is dominant. By Section~\ref{sec:introduction} its scheme fiber over a smooth $S$ is $\tc$.
Generic smoothness in characteristic zero now gives an affirmative answer, with fiber dimension $23-19=4$.

The upper bound on the dimension of the singular locus will be attained throughout the following family.
The analytic equation is of type $D_\infty$ in the terminology of~\cite[Section~1]{Siersma} and~\cite[Theorem~1.2]{Zaharia}.
\begin{theorem}\label{thm:jump}
\bookmark[level=2,dest=theorem.\thetheorem]{Theorem \thetheorem.
A family with a singular axis}
For $\kappa\in\CC\setminus\{0,4\}$ let $S_\kappa=V(F_\kappa)$ and $C_0$ be given by
\[
 \begin{aligned}
 F_\kappa(a,b,c,d)&=\kappa d^3+a^2d-b^3-4ad^2+6bcd-2c^3,\\
 C_0&=\big\{[s^3:s^2t:st^2:t^3]\mid [s:t]\in\PP^1\big\}.
 \end{aligned}
\]
Then $S_\kappa$ is smooth, $[C_0]\in\mathcal T_{S_\kappa}$, and there is an analytic isomorphism of germs
\[
 (\mathcal T_{S_\kappa},[C_0])\simeq
 \big(\{y_1^2+y_2^2+y_3^2+U^2V=0\}\subset\CC^5,0\big).
\]
The germ is irreducible, its Zariski tangent space has dimension five, and its reduced singular locus is a smooth curve.
\end{theorem}

Proposition~\ref{prop:polar} will recognize singular points by means of polar quadrics for any smooth $S$.
Identifying the analytic germ takes more work.
After elimination and a change of coordinates, the equation in this family takes the form
\[
        y_1^2+y_2^2+y_3^2+g(u,v)=0,\qquad
        g(u,v)=18\kappa u^2v+O\big((u,v)^4\big).
\]
How much does the cubic term tell us?
Adding just $v^4$ to $18\kappa u^2v$ would give an isolated critical point.
We control the higher terms by means of the polar criterion.
We shall find an arc of singular points projecting onto the germ of the line $u=0$.
It follows that $g(0,v)=g_u(0,v)=0$, so $u^2$ divides $g$.
This explains why we take care to preserve two particular coefficients of the parametrization throughout the elimination.

\subsection*{A criterion using polar quadrics}
Write $V_n=\CC[s,t]_n$ and $\nu=(s^3,s^2t,st^2,t^3)^{\mathsf T}$.
A matrix $M\in\GL_4$ determines both a parametrized cubic $M\nu$ and a binary nonic
\[
                     \Phi_F(M)=F(M\nu)\in V_9 .
\]
Maximal contact means that this nonic is a nonzero ninth power.
By changing the parameter we can make it $t^9$. We first account for the freedom left in this normalization.

Let $G$ be the image of $\GL_2$ acting on $\nu$ by linear substitution.
The map $\GL_4\to\HH$, $M\mapsto[M\nu]$, is a $G$-torsor. Indeed, a projective automorphism preserving the twisted cubic acts on its normalization, and scalar matrices already lie in $G$.
The kernel $\mu_3$ of $\GL_2\to G$ acts trivially on $V_9$, so $\Phi_F$ is equivariant for the action of $G$.
The substitutions preserving $t^9$ are precisely
\[
       (s,t)\longmapsto(\alpha s+\beta t,\zeta t),
          \qquad \alpha\ne0,\quad\zeta^9=1 .
\]
Modulo $\mu_3$ they form a smooth group of dimension two.
Choosing coordinates at the mark and extracting a ninth root of a unit gives a normalization \'etale locally, unique up to this group.
Thus $\Phi_F^{-1}(t^9)\to\tc$ is a torsor under this stabilizer.
Analytically it is locally a product projection with a smooth two-dimensional factor, including over singular points of $\tc$.

\step{The tangent space}
Choose coordinates so that $C=[\nu]$ and $F(\nu)=t^9$.
For $(x_0,x_1,x_2,x_3)=(a,b,c,d)$ set
\[
 A_i=F_{x_i}(\nu),\qquad W=\langle A_0,A_1,A_2,A_3\rangle\subset V_6 .
\]
The sextics have no common zero, since Euler's identity would make it a singular point of $S$.
As $N$ varies over all matrices, the four entries $B_i$ of $N\nu$ range independently over $V_3$.
Thus $(d\Phi_F)_I(N)=\sum_i A_iB_i$ has image the span $WV_3$ of the products.
The tangent space of the level is the kernel of this differential.
Removing the two reparametrization directions gives
\begin{equation}\label{eq:differential}
  \dim T_{[C]}\tc=16-\dim(WV_3)-2=4+\dim(V_9/WV_3).
\end{equation}

Which geometric condition makes the multiplication map fail to be onto?
The answer involves the conic
\[
          \Gamma_{C,p}=\{[3s^2:2st:t^2:0]\mid[s:t]\in\PP^1\},
          \qquad p=[\nu(1,0)] .
\]
Its parametrization is the derivative of $\nu$ in the direction $(1,0)$ of the marked parameter.
For $M\nu$ we take the image of this conic under $M$.
A linear substitution fixing $[1:0]$ preserves that direction up to scale, so the chain rule makes $\Gamma_{C,p}$ independent of the chosen parametrization.
Write $\partial_qF=\sum_i q_i F_{x_i}$ for the polar of $F$ with pole $q=[q_0:q_1:q_2:q_3]$.

The gradient map $\gamma_F:\PP^3\to(\PP^3)^\vee$ sends $r$ to the hyperplane with coefficients $\nabla F(r)$.
It is everywhere defined by smoothness and Euler's identity.
For the osculating plane $H$ put
\[
                k(C)=\operatorname{length}\big(C\cap\gamma_F^{-1}([H])\big).
\]
This intersection is finite, since $\gamma_F^*\OO(1)=\OO(2)$ is ample.

\begin{proposition}\label{prop:polar}
\bookmark[level=3,dest=theorem.\thetheorem]{Proposition \thetheorem. The polar criterion and the differential}
Let $k=k(C)$ and $\xi=\rho_F([C])$. Then $0\le k\le5$ and
\[
 \dim T_{[C]}\rho_F^{-1}(\xi)=k,\qquad
 \operatorname{rank}(d\rho_F)_{[C]}=\max(4-k,0),\qquad
 \dim T_{[C]}\tc=\max(4,k).
\]
The point $[C]$ is singular if and only if $k=5$, equivalently if and only if $C$ is contained in the polar quadric $V(\partial_qF)$ for some $q\in\Gamma_{C,p}$.
In this case $q$ is unique.
\end{proposition}
\begin{proof}
Differentiating $F(\nu)=t^9$ with respect to $s$ gives
\begin{equation}\label{eq:syzygy}
                       3s^2A_0+2stA_1+t^2A_2=0 .
\end{equation}
Hence for binary quintics $P,Q$ we have
\[
            A_0=tP,\qquad 2A_1=-3sP-tQ,\qquad A_2=sQ .
\]
The two quintics cannot both vanish, since $A_3$ alone cannot be base point free.
The relation tested by the point of $\Gamma_{C,p}$ with parameter $[\sigma:\tau]$ is
\[
    3\sigma^2 A_0+2\sigma\tau A_1+\tau^2 A_2
       =(\sigma t-\tau s)(3\sigma P-\tau Q).
\]
Thus the required pole exists exactly when $P,Q$ are dependent, and then it is unique.

The same pair computes the differential. Indeed,
\[
                       WV_3=PV_4+QV_4+A_3V_3 .
\]
The first and third partials supply $tPV_3$ and $sQV_3$.
Multiplying $2A_1$ by $s^3$ and $t^3$ supplies the two missing products $s^4P$ and $t^4Q$ modulo these spaces.

Let $D=\gcd(P,Q)$ with one of the two forms allowed to vanish identically.
Since $H=(d=0)$, the inverse image in the definition of $k$ is cut out on $C$ by $A_0,A_1,A_2$.
The displayed expressions for these three forms give the ideal of $(P,Q)$ locally on both $s\ne0$ and $t\ne0$. Thus $k=\deg D\le5$, with multiplicities included, and
\[
                      PV_4+QV_4=DV_{9-k}.
\]
Indeed, when both forms are nonzero, the relations with quartic coefficients are the multiples of $(Q/D,-P/D)$ by forms of degree $k-1$. They form a space of dimension $k$, with the convention $V_j=0$ for $j<0$. Thus the inclusion is an equality by dimension. If one form vanishes the equality is immediate.

On the normalized level a tangent vector is given by four cubics $(X_0,X_1,X_2,K)$ satisfying $\sum_{i=0}^2 A_i X_i + A_3 K=0$.
Since $A_3$ and $D$ have no common zero, the possible last entries are precisely $K\in DV_{3-k}$.
For a frame $M$, the linear form cutting out the osculating plane on the level is $d\circ M^{-1}$, and its cube is the form recorded by $\rho_F$.
For $M=I+\epsilon N$ the variation of this linear form restricts on $\nu$ to $-K$.
Restriction of linear forms to $C$ is an isomorphism onto $V_3$, and taking the cube has injective differential at $d$.
The torsor projection is smooth. Consequently $d\rho_F$ has rank $\max(4-k,0)$.

The tangent space with $K=0$ on the level has dimension $12-(10-k)=2+k$.
Removing the two vertical directions gives fiber tangent dimension $k$.
Hence the tangent dimension of $\tc$ is $\max(4,k)$, which exceeds four exactly when $k=5$. By Theorem~\ref{thm:twisted}, this is precisely the singular case. It is also exactly the case of dependent quintics, as required.
\end{proof}

\begin{remark}
Vanishing of $d\rho_F$ alone does not detect singularity. Take
\[
                 F=d^3+a^2c-ab^2+ad^2-2bcd+c^3 .
\]
Then $F(\nu)=t^9$ and the first three partials on $\nu$ are
$(t^2,-2st,s^2)(s^4+t^4)$. Thus $k=4$ and $[C_0]$ is a smooth point with zero differential.
To check smoothness of the surface, the four partials on $d=0$ force $a=b=c=0$.
On $d=1$ the critical equations give $c=-ab$, $2a^2b=1-b^2$ and $a^2(1+3b^2)=2b$.
Hence $(1+b^2)(1-3b^2)=0$. By Euler's identity the critical value is $1+2a(1+b^2)/3$.
It is one if $b^2=-1$. If $b^2=1/3$, then $a^2=b$, which excludes $a=-9/8$ and again gives a nonzero value.
\end{remark}

\subsection*{Contraction of the singular locus}
\begin{theorem}\label{thm:normality}
\bookmark[level=3,dest=theorem.\thetheorem]{Theorem \thetheorem. Normality and contraction}
For every smooth cubic surface $S$, the differential of $\rho_F$ vanishes at every singular point of $\tc$.
The singular locus has finite image in $A$ and dimension at most one. In particular $\tc$ is normal.
If $S$ has no Eckardt points, all singularities of $\tc$ are isolated.
\end{theorem}
\begin{proof}
The rank formula in Proposition~\ref{prop:polar} gives the vanishing of the differential.
Restrict to the smooth locus of any reduced irreducible component of $\operatorname{Sing}(\tc)$.
In characteristic zero the generic rank of this restricted map equals the dimension of its image. Each component therefore maps to a point.
Lemma~\ref{lem:boundary} gives the dimension bound and the assertion in the absence of Eckardt points.
Since $\tc$ is Cohen--Macaulay by Theorem~\ref{thm:twisted} and regular in codimension one, it is normal by Serre's criterion.
\end{proof}

We record the effect of singularity on the auxiliary surface.
For a singular point $[C]$ use the normalized coordinates above, so $\eta=d^3$.
An affine substitution in $s/t$ puts the pole $q$ at $[0:0:1:0]$ if $q\ne p$.
Write $G=F-d^3$ and $B_i=G_{x_i}(\nu)$.
The polar condition gives $B_2=0$ or $B_0=0$ according as $q\ne p$ or $q=p$.
Differentiating $G(\nu)=0$ in both variables gives
\[
  3s^2B_0+2stB_1+t^2B_2=0,\qquad
  s^2B_1+2stB_2+3t^2B_3=0.
\]
Solving these identities using coprimality of $s,t$ yields
\begin{equation}\label{eq:gradientcases}
 (B_0,B_1,B_2,B_3)=
 \begin{cases}
 (2t^3,-3st^2,0,s^3)P_3,& q\ne p,\\
 (0,t^2,-2st,s^2)P_4,& q=p,
 \end{cases}
\end{equation}
where $P_j\in V_j$.
In either case $P_j(1,0)\ne0$, since the gradients of $F$ and $G$ agree at $p$ and $S$ is smooth.
In particular $H=T_pS$. Moreover the singular scheme of $S_\eta$ cuts out on $C$ exactly the divisor of $P_j$, of length $j$, since the displayed entries multiplying $P_j$ have no common zero.

For a direct check of the vanishing of the last row, put $t=1$ and $x=s$.
In the two cases of~\eqref{eq:gradientcases} the linearized equations are respectively
\[
 P_3(x,1)(2X_0-3xX_1+x^3K)+3K=0,\qquad
 P_4(x,1)(X_1-2xX_2+x^2K)+3K=0.
\]
Here $X_i,K$ have degree at most three, and $P_j(x,1)$ has degree exactly $j$.
In the second equation $P_4(x,1)$ divides $K$, giving $K=0$.
In the first $K$ is a scalar multiple of $P_3(x,1)$. After division by $P_3(x,1)$ the degree-six term of $x^3K$ forces the scalar to vanish.

\subsection*{The local equation in the one-parameter family}
\begin{proof}[Proof of Theorem~\ref{thm:jump}]
Substituting $\nu$ in $F_\kappa$ cancels the two terms in $s^6t^3$.
The coefficients of $s^3t^6$ add up to $-4+6-2=0$.
Thus $F_\kappa(\nu)=\kappa t^9$ and $p=[1:0:0:0]$.
The polar with pole $[0:0:1:0]\in\Gamma_{C_0,p}$ is $6(bd-c^2)$.
It vanishes on $C_0$, so Proposition~\ref{prop:polar} will give singularity as soon as we check that $S_\kappa$ is smooth.

On $d=0$ the partial derivatives in $b,c$ force $b=c=0$, and the derivative in $d$ then forces $a=0$.
On $d=1$ the critical equations are
\[
            2a-4=0,\qquad -3b^2+6c=0,\qquad 6b-6c^2=0 .
\]
Thus $a=2$, $b=c^2$ and $c(c^3-2)=0$.
Substitution gives the critical values $\kappa-4$ and $\kappa$. Thus $S_\kappa$ is smooth precisely for $\kappa\ne0,4$.

The osculating plane $d=0$ cuts out the three concurrent lines $b^3+2c^3=0$.
Here $\eta=\kappa d^3$, so the auxiliary equation on $d=1$ has the same critical points with critical values lowered by $\kappa$.
It has precisely three singular points $[2:c^2:c:1]$ with $c^3=2$.
The affine Hessian determinant there is $2(72bc-36)=216$, so all three are ordinary double points.
This is an Eckardt plane with a singular auxiliary surface, outside the hypotheses of Proposition~\ref{prop:fiber}.

\step{A slice for the parametrizations}
On the chart $t=1$ put $x=s$ and $\nu_0=(x^3,x^2,x,1)^{\mathsf T}$.
A nearby parametrization has the form $\nu_0+X$, where
$X=(A,B,H,K)^{\mathsf T}\in(\CC[x]_{\le3})^4$.
Here $H$ denotes the variation of the third entry.
We work on the level $F_\kappa(\nu_0+X)=\kappa$, equivalently the unit level for $F_\kappa/\kappa$. We normalize the second entry by imposing
\[
                   [x^2]B=[x]B=0 ,
\]
where brackets denote coefficient extraction.
Indeed, near the identity the residual substitutions are $x\mapsto(1+\alpha)x+\beta$.
Their first-order effect on $x^2$ is $2\alpha x^2+2\beta x$.
The derivative in the two parameters is $2I_2$, so the analytic implicit function theorem gives a unique nearby substitution restoring these coefficients.
By the torsor description, the intersection of this slice with the level represents the germ of $\tc$ for $S=S_\kappa$ at $[C_0]$.
Denote the fourteen-dimensional linear space of allowed $X$ by $\mathcal A$.

\step{Five parameters and one equation}
Define $\mathcal F:\mathcal A\to\CC[x]_{\le9}$ by $\mathcal F(X)=F_\kappa(\nu_0+X)-\kappa$, and let $J=(d\mathcal F)_0$.
For $P=x^3-2$ the gradient along $\nu_0$ is $(2P,-3xP,0,x^3P+3\kappa)$.
Thus
\[
                   JX=P(2A-3xB)+(x^3P+3\kappa)K .
\]
If $JX=0$, then $3K\equiv0\bmod P$.
Since $\deg K\le3$, we have $K=cP$ for a scalar $c$.
Dividing by $P$ gives $3xB-2A=c(x^3P+3\kappa)$.
The left side has degree at most four, while the right side has degree six for $c\ne0$.
Hence $K=0$ and $2A=3xB$.
The slice allows only a constant and an $x^3$ term in $B$, and the degree bound on $A$ rules out the latter.
Consequently $\ker J$ consists of the vectors
\begin{equation}\label{eq:kernel}
  X_0=(3rx,2r,H,0)^{\mathsf T},\qquad H=ux^3+vx^2+wx+z .
\end{equation}
In particular $\dim\ker J=5$ and $\operatorname{rank}J=9$.

The single linear functional we need to retain is
\[
                 \lambda(f)=(4-3\kappa)[x^8]f+2[x^5]f+[x^2]f .
\]
Indeed, for $\deg M\le4$ and $\deg K\le3$ the only contributions are
\[
 \lambda(PM)=(2-2)[x^2]M=0,\qquad
  \lambda((x^3P+3\kappa)K)=(4-3\kappa-4+3\kappa)[x^2]K=0 .
\]
Thus $\im J\subseteq\ker\lambda$.
Both spaces have dimension nine since $\lambda(x^2)=1$, so they coincide.

We want to read $u$ and $v$ directly from the parametrization even after solving the nine independent equations. To do so, choose the complement
\[
 \mathcal L=\{(A,B,H,K)^{\mathsf T}\in\mathcal A:H=0,\ B(0)=0\}.
\]
Its dimension is $4+1+4=9$ and~\eqref{eq:kernel} gives $\mathcal L\cap\ker J=0$.
Thus $J|_{\mathcal L}:\mathcal L\to\im J$ is an isomorphism.
Write $\Pi f=f-\lambda(f)x^2$ for projection onto $\im J$.
The implicit function theorem applied to
\[
              \Pi\mathcal F(X_0+Z)=0,\qquad Z\in\mathcal L,
\]
gives a unique analytic solution $Z=\Psi(X_0)$ near zero with $\Psi(0)=0$.
Differentiating in $X_0$ gives $d\Psi(0)=0$ because $JX_0=0$.
These nine equations leave one analytic equation in the five variables of~\eqref{eq:kernel},
\[
                f(X_0)=\lambda\big(\mathcal F(X_0+\Psi(X_0))\big)=0 .
\]
In particular $u,v$ are still the coefficients of $x^3,x^2$ in the third entry of the parametrization, since $\Psi$ has zero third entry.

\step{The null plane of the quadratic part}
Let $f_j$ be the homogeneous part of $f$ of degree $j$. To find $f_2$ we may ignore $\Psi$ entirely, since its quadratic term enters through $\lambda J=0$.
The second-order term of $\mathcal F(X_0)$ is
\[
       (3rx)^2-3x^2(2r)^2+12rH-6xH^2 .
\]
Here $\lambda(H)=v$ and
$\lambda(xH^2)=2[x^4]H^2+[x]H^2=2v^2+4uw+2wz$.
Hence
\[
 f_2=-3r^2+12rv-6(2v^2+4uw+2wz)
    =-3(r-2v)^2-12w(z+2u).
\]
In the coordinates $\xi=(r-2v,w,z+2u)$ this is nondegenerate in the three $\xi$ variables.
Its radical is the plane $\xi=0$.
Putting $H_0=uP+vx^2$, we write the corresponding vector as
\[
                 Y=Y(u,v)=(6vx,4v,H_0,0)^{\mathsf T}.
\]

\step{The correction of order two}
For $f_3$ the correction matters.
Only the restriction to the radical will survive the splitting of the quadratic part, so we solve along $Y$ alone.
Write $\Psi(\epsilon Y)=\epsilon^2 Z+O(\epsilon^3)$.
The coefficient of $\epsilon^3$ in $\Psi$ contributes through $\lambda J$ and drops out.
Before correction the error of order two along $Y$ is
\[
 \begin{aligned}
  E_2&=-12v^2x^2+24vH_0-6xH_0^2\\
     &=-6P\big((u^2x+2uv)P+v^2x^2\big).
 \end{aligned}
\]
As $\lambda(E_2)=f_2(Y)=0$, the projected equation gives $JZ=-E_2$.
Since $P$ divides $E_2$, the same reduction modulo $P$ as above gives $Z_4=cP$.
After division by $P$ the right-hand side has degree at most four, so again $c=0$.
Now $Z\in\mathcal L$ implies $Z_3=0$ and $Z_2$ is a multiple of $x^3$.
We are left with
\[
             2Z_1-3xZ_2=6\big((u^2x+2uv)P+v^2x^2\big).
\]
Comparing coefficients of $x^4$ gives $Z_2=-2u^2x^3$, and the remaining terms give
\[
               Z_1=6uvP-6u^2x+3v^2x^2 .
\]

With this correction the coefficient of $\epsilon^3$ in $\mathcal F(\epsilon Y+\epsilon^2Z)$ is
\[
       R=2Y_1Z_1-6x^2Y_2Z_2+6H_0Z_2-Y_2^3-2H_0^3 .
\]
Only the powers $x^2,x^5,x^8$ enter $\lambda$.
Since $P=x^3-2$, we can discard all monomials of degree other than two modulo three. In $H_0^3$, for instance, this leaves just
$3u^2v x^2P^2=3u^2v(x^8-4x^5+4x^2)$.
Collecting the coefficients gives
\nopagebreak
\[
\begin{array}{c|rrr}
  & [x^2] & [x^5] & [x^8] \\ \hline
 2Y_1Z_1-6x^2Y_2Z_2+6H_0Z_2-Y_2^3
     &-72u^2v &36u^2v &0\\
 -2H_0^3 &-24u^2v &24u^2v &-6u^2v
\end{array}
\]
\nopagebreak
and therefore
\[
             f_3(Y)=\lambda(R)=\big(-96+2\cdot60-6(4-3\kappa)\big)u^2v=18\kappa u^2v .
\]

\step{Splitting off three squares}
We carry out the splitting with $u,v$ as parameters. In the linear coordinates $(\xi,u,v)$ chosen above, solve $\partial_\xi f=0$ for $\xi=\psi(u,v)$.
The transverse Hessian is invertible and $f_2$ has no mixed terms involving $u,v$.
The implicit function theorem therefore gives $\psi(0)=0$ and $d\psi(0)=0$.
Put $g(u,v)=f(\psi(u,v),u,v)$.
Substituting $\psi$ into $f_2$ gives terms of order at least four.
Every cubic monomial containing a transverse variable also becomes a term of order at least four.
Thus $g$ has cubic part $f_3(Y)$.

To see precisely which coordinates change, set $\xi'=\xi-\psi(u,v)$.
Taylor expansion in $\xi'$ has no linear term and gives
\[
           f=g(u,v)+(\xi')^{\mathsf T}B(\xi',u,v)\xi'
\]
for a symmetric analytic matrix $B$ invertible at zero.
After a constant linear change over $\CC$ we may assume $B(0)=I$.
The convergent series for $(I+(B-I))^{1/2}$ gives a symmetric analytic square root.
Hence $y=B^{1/2}\xi'$ is an invertible analytic change with $u,v$ untouched.
We have obtained
\begin{equation}\label{eq:split}
               y_1^2+y_2^2+y_3^2+g(u,v)=0,\qquad
               g(u,v)=18\kappa u^2v+O\big((u,v)^4\big).
\end{equation}
The remaining terms are analytic and of order at least four. To control all of them at once, we return to the polar quadric.

\step{An arc in a single fiber}
We now use the three nodes of the auxiliary surface.
Keep the osculating plane $d=0$ and the form $\eta=\kappa d^3$ fixed.
For the three roots $\delta$ of $\delta^3=2$ put
$\ell_\delta=b+\delta c+\delta^2d$.
The identity
\[
 F_\kappa-\kappa d^3=d(a-2d)^2-\prod_{\delta^3=2}\ell_\delta
\]
follows by expanding the product.
On the original curve $\nu_0$ we have $a-2d=P=x^3-2$ and
\[
            \ell_\delta(\nu_0)=x^2+\delta x+\delta^2
                          =\frac{P(x)}{x-\delta}.
\]
Thus each node has a preimage $x=\delta$, and each of the three quadratic factors on the curve vanishes at two of these preimages.

This suggests moving the three preimages while keeping the same pattern of zeros.
For $h$ near zero set
\[
 \begin{aligned}
 r_\delta&=\delta-h\delta^2,&
 T(x)&=\prod_\delta(x-r_\delta)=x^3+6hx+4h^3-2,\\
 k_\delta&=1+h\delta,&
 m_h&=\prod_\delta k_\delta=1+2h^3 .
 \end{aligned}
\]
Why include the weights $k_\delta$?
Since $T/(x-r_\delta)=x^2+r_\delta x+r_\delta^2+6h$ and
$k_\delta r_\delta=\delta-2h^2$, the coefficients of $x^2$ and $x$ in $k_\delta T/(x-r_\delta)$ are affine linear in $\delta$.
The coefficient of $\delta^2$ is therefore independent of $x$, as the fixed osculating plane requires.
In fact, using $\delta^3=2$ gives
\[
 k_\delta\frac{T(x)}{x-r_\delta}
   =(x^2-2h^2x+4h)+\delta(hx^2+x+4h^2)+\delta^2m_h .
\]
Taking these three coefficients as $b,c,d$ and putting $a=T+2d$ gives
\[
 W_h=M_h\nu_0,\qquad
 M_h=\begin{pmatrix}
       1&0&6h&8h^3\\
       0&1&-2h^2&4h\\
       0&h&1&4h^2\\
       0&0&0&m_h
      \end{pmatrix}.
\]
Here $M_0=I$ and $\det M_h=m_h^2\ne0$ near zero.
Multiplying the three identities for $\ell_\delta(W_h)$ gives $m_hT^2$.
The factorization of $F_\kappa-\kappa d^3$ gives $F_\kappa(M_h\nu)=\kappa m_h^3t^9$ after homogenization.
Thus the entire arc belongs to the fiber with $\eta=\kappa d^3$.

\Needspace{6\baselineskip}
The same factorization gives the polar condition.
Let $q_h$ be the third column of $M_h$, that is, the coefficient of $x$ in $W_h$.
Since $q_h=M_h\partial_s\nu(0,1)$, its projective class belongs to the conic of possible poles.
We have $\ell_\delta(q_h)=k_\delta r_\delta$, and the $a$- and $d$-coordinates of $q_h$ are $6h$ and $0$.
Differentiating the product in this direction gives
\[
 \begin{aligned}
 \partial_{q_h}\Big(\prod_\delta\ell_\delta\Big)(W_h)
   &=m_hT\sum_\delta r_\delta(x-r_\delta)\\
   &=12h\,m_hT
    =\partial_{q_h}\big(d(a-2d)^2\big)(W_h),
 \end{aligned}
\]
because $\sum r_\delta=0$ and $\sum r_\delta^2=-12h$.
It follows that $\partial_{q_h}F_\kappa$ vanishes along the curve.
Proposition~\ref{prop:polar} proves that every point of the arc is singular.

\step{The image of the arc in the slice}
Choose the analytic square root $k_h=\sqrt{m_h}$ with $k_0=1$.
The same embedded curves have normalized parametrizations
\[
              \widehat W_h(x)=m_h^{-1}W_h(k_hx+h^2).
\]
Homogeneity gives $F_\kappa(\widehat W_h)=\kappa$.
Completing the square in the second entry and expanding the third gives
\[
 \begin{aligned}
  (\widehat W_h)_2&=x^2+\frac{4h-h^4}{m_h},\\
  (\widehat W_h)_3&=hx^2+k_hx+\frac{h^5+5h^2}{m_h}.
 \end{aligned}
\]
Here the entries are numbered from one.
The first identity gives both slice conditions.
The second gives $0,h$ as the coefficients of $x^3,x^2$ in the third entry.
These are precisely the coefficients left untouched by the choice of $\mathcal L$ and by the splitting. In~\eqref{eq:split} the arc therefore projects \emph{exactly} to $(u,v)=(0,h)$.

\step{The analytic normal form}
At a singular point of~\eqref{eq:split} the derivatives with respect to $y_i$ force $y_1=y_2=y_3=0$.
The equation and its $u$-derivative along our arc therefore give
\[
                    g(0,v)=g_u(0,v)=0
\]
for all $v$ near zero.
In the convergent expansion of $g$ in powers of $u$ the constant and linear coefficients vanish identically.
It follows from~\eqref{eq:split} that
\[
                g(u,v)=u^2G(u,v),\qquad G(u,v)=18\kappa v+O\big((u,v)^2\big).
\]
The change $(U,V)=(u,G(u,v))$ has Jacobian determinant $18\kappa\ne0$ at zero.
The analytic inverse function theorem gives the claimed equation
\[
                          y_1^2+y_2^2+y_3^2+U^2V=0 .
\]
There is no linear term, so the tangent space has dimension five.
A factorization into two nonunits would express the rank-three quadratic part as a product of two linear forms, which has rank at most two.
Thus the analytic germ is irreducible and reduced.
The partial derivatives generate $(y_1,y_2,y_3,UV,U^2)$.
Its radical is $(y_1,y_2,y_3,U)$, defining the smooth $V$-axis.
Away from the origin on this axis, $V$ has a local analytic square root and the transverse equation is a sum of four squares.
\end{proof}

\subsection*{Which surfaces attain the bound?}

\begin{theorem}\label{thm:classification}
\bookmark[level=3,dest=theorem.\thetheorem]{Theorem \thetheorem. The one-dimensional singular locus}
For a smooth cubic surface $S$, the following conditions are equivalent.
\begin{enumerate}
\item The singular locus of $\tc$ has dimension one.
\item A singular point of $\tc$ has an Eckardt osculating plane.
\item $S$ is projectively equivalent to $S_\kappa$ of Theorem~\ref{thm:jump} for some $\kappa\in\CC\setminus\{0,4\}$.
\item $\tc$ has a point with analytic equation $y_1^2+y_2^2+y_3^2+U^2V=0$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:normality} a one-dimensional singular component is contained in a fiber of $\rho_F$.
Lemma~\ref{lem:boundary} forces its osculating plane to be an Eckardt plane. This proves (1) implies (2).

Suppose (2) holds. Use the coordinates of~\eqref{eq:gradientcases}.
Since $H=T_pS$, the point $p$ is the unique singular point of the three concurrent lines in $H$.
In particular $G(a,b,c,0)$ is a square-free binary cubic in $b,c$.
Thus $G_c(1,t,t^2,t^3)$ vanishes to order at least two. The second case of~\eqref{eq:gradientcases} would give a nonzero linear term, so $q\ne p$.

The coefficient $\alpha$ of $a^2d$ is nonzero by smoothness at $p$.
Complete the square to write
\[
 G=\alpha d A^2+R(b,c,d),\quad A=a+\beta b+\gamma c+\delta d,
 \qquad T(x)=x^3+\beta x^2+\gamma x+\delta .
\]
Since $G(\nu)=G_c(\nu)=0$, on $t=1$ we have
\[
 R(x^2,x,1)=-\alpha T(x)^2,\qquad
 R_c(x^2,x,1)=-2\alpha\gamma T(x).
\]
Write $v,y,z,h$ for the coefficients in $R$ of $b^2c,bc^2,bcd,c^3$, respectively.
The coefficients of $x^5,x^3$ in the first identity and $x^4,x^3,x^2$ in the second give
\[
 v=-2\alpha\beta,\quad z+h=-2\alpha(\delta+\beta\gamma),
 \qquad v=0,\quad 2y=-2\alpha\gamma,\quad z+3h=-2\alpha\beta\gamma .
\]
Hence $\beta=0$ and
\[
 R(b,c,0)=-\alpha(b^3+\gamma bc^2-\delta c^3)
          =\alpha c^3 T(-b/c).
\]
The three lines are distinct, so $T$ has three distinct roots $r_i$.

Since $G_a(\nu(x,1))=2\alpha T(x)$, equation~\eqref{eq:gradientcases} gives $P_3(x,1)=\alpha T(x)$. All four partials of $G$ vanish at the three corresponding points of $C$. At those points $A=0$, so the plane cubic $R=0$ is singular at
\[
                          [r_i^2:r_i:1],\qquad i=1,2,3 .
\]
These points are noncollinear by the Vandermonde determinant. Each line joining two of them is a component of $R=0$, since otherwise its intersection number with the cubic would be at least four.
In barycentric coordinates $z_i$ for the three affine points we therefore have
\[
       d=z_1+z_2+z_3,\qquad
       F=\alpha d A^2+\omega z_1z_2z_3+d^3,\quad\omega\ne0.
\]

Index these coordinates by the roots $\theta^3=2$.
Introduce new coordinates $b',c'$ by the invertible linear substitution
\[
              z_\theta=\frac{b'+\theta c'+\theta^2d}{3\theta^2}.
\]
Indeed their sum is $d$, and $108\prod_\theta z_\theta=\prod_\theta(b'+\theta c'+\theta^2d)$.
Set $\kappa=-108/\omega$ and $a'=\sqrt{\kappa\alpha}\,A+2d$.
The factorization in the proof of Theorem~\ref{thm:jump} gives
\[
       \kappa F=d(a'-2d)^2-\prod_{\theta^3=2}(b'+\theta c'+\theta^2d)+\kappa d^3
                =F_\kappa(a',b',c',d).
\]
Smoothness excludes $\kappa=4$, proving (3).
Projective changes of coordinates transport the contact scheme, so (3) implies (4) by Theorem~\ref{thm:jump}.
The singular axis of that germ and Theorem~\ref{thm:normality} give (1).
\end{proof}

\Needspace{13\baselineskip}
\section*{Declarations}
\noindent\textbf{Reproducibility.}
The supplementary script \texttt{verify\_cubic\_contact.py} uses exact arithmetic in SymPy.
It checks the net count, the Eckardt fiber ideal, the polar identities, the obstruction calculation with symbolic $\kappa$, the singular arc and the coefficient identities in the classification.
The independent Lean file \texttt{ContactDifferential.lean} verifies the polynomial elimination giving a zero last row for tangent vectors in the two polar cases. The geometric arguments are given in the text.

\smallskip\noindent\textbf{Use of generative AI.}
OpenAI's ChatGPT (Codex) was used to develop and test mathematical arguments, construct examples, identify related literature, and draft and revise the manuscript and verification code.


\begin{thebibliography}{99}
\bibitem{BC}
Banerjee, I., Chen, W.
Choosing points on cubic plane curves: rigidity and flexibility.
Adv. Math. \textbf{418}, 108959 (2023).
\doi{10.1016/j.aim.2023.108959}

\bibitem{BK}
Buckley, A., Ko\v{s}ir, T.
Determinantal representations of smooth cubic surfaces.
Geom.
Dedicata \textbf{125}, 115--140 (2007).
\doi{10.1007/s10711-007-9144-x}

\bibitem{CR}
Catanese, F., with Part~II coauthored by Ruhland, N.
Genus $2$ pencils on surfaces with $p_g=K^2=1$, envelopes, and conics tangent to plane cubic curves.
Preprint (2026).
\href{https://arxiv.org/abs/2603.03132v3}{arXiv:2603.03132v3}

\bibitem{BPS}
Choi, J., van Garrel, M., Katz, S., Takahashi, N.
Log BPS numbers of log Calabi--Yau surfaces.
Trans. Amer. Math. Soc. \textbf{374}, 687--732 (2021).
\doi{10.1090/tran/8234}

\bibitem{MI}
Choi, J., van Garrel, M., Katz, S., Takahashi, N.
Sheaves of maximal intersection and multiplicities of stable log maps.
Selecta Math. (N.S.) \textbf{27}, 61 (2021).
\doi{10.1007/s00029-021-00671-0}

\bibitem{Open}
Ciliberto, C., Dedieu, Th., Flamini, F., Pardini, R., Galati, C., Rollenske, S.
Open problems.
Boll.
Unione Mat. Ital. \textbf{11}, 5--11 (2018).
\doi{10.1007/s40574-018-0158-0}

\bibitem{CvG}
Colombo, E., van Geemen, B.
A family of marked cubic surfaces and the root system $D_5$.
Int. J. Math. \textbf{18}, 505--525 (2007).
\doi{10.1142/S0129167X07004163}

\bibitem{DIMP}
Dimca, A., Ilardi, G., Malara, G., Pokora, P.
Construction of free curves by adding osculating conics to a given cubic curve.
Int. Math. Res. Not. IMRN \textbf{2025}, no.~1, rnae273 (2025).
\doi{10.1093/imrn/rnae273}

\bibitem{Dolgachev}
Dolgachev, I.V.
Classical Algebraic Geometry: A Modern View.
Cambridge University Press, Cambridge (2012).
\doi{10.1017/CBO9781139084437}

\bibitem{DK}
Dubouloz, A., Kishimoto, T.
Log-uniruled affine varieties without cylinder-like open subsets.
Bull. Soc. Math.
France \textbf{143}, 383--401 (2015).
\doi{10.24033/bsmf.2692}

\bibitem{HRS}
Harris, J., Roth, M., Starr, J.
Curves of small degree on cubic threefolds.
Rocky Mountain J. Math. \textbf{35}, 761--817 (2005).
\doi{10.1216/rmjm/1181069707}

\bibitem{Hitchin}
Hitchin, N.
The central sphere of an ALE space.
Q. J. Math. \textbf{72}, 253--276 (2021).
\doi{10.1093/qmath/haaa051}

\bibitem{IkedaTangent}
Ikeda, A.
The varieties of tangent lines to hypersurfaces in projective spaces.
Comm.
Algebra \textbf{40}, 3716--3725 (2012).
\doi{10.1080/00927872.2011.594134}.
\href{https://arxiv.org/abs/1012.2186}{arXiv:1012.2186}

\bibitem{LLSvS}
Lehn, C., Lehn, M., Sorger, C., van Straten, D.
Twisted cubics on cubic fourfolds.
J.
Reine Angew. Math. \textbf{731}, 87--128 (2017).
\doi{10.1515/crelle-2014-0144}

\bibitem{Lv}
Lvovski, S.
On monodromy in families of elliptic curves over $\mathbb C$.
Mosc. Math. J. \textbf{19}, 597--613 (2019).
\doi{10.17323/1609-4514-2019-19-3-597-613}

\bibitem{Siersma}
Siersma, D.
Isolated line singularities.
In \emph{Singularities, Part~2} (Arcata, Calif., 1981), Proc. Sympos.
Pure Math. \textbf{40}, Part~2, 485--496.
Amer. Math. Soc., Providence, RI (1983).
\doi{10.1090/pspum/040.2/713274}

\bibitem{Stacks}
The Stacks Project Authors.
The Stacks Project, Miracle flatness.
\href{https://stacks.math.columbia.edu/tag/00R4}{Tag 00R4}.

\bibitem{Zaharia}
Zaharia, A.
Characterizations of simple isolated line singularities.
Canad. Math. Bull. \textbf{42}, 499--506 (1999).
\doi{10.4153/CMB-1999-057-2}
\end{thebibliography}
\end{document}